\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=24mm,right=24mm,top=25mm,bottom=23mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,graphicx,xcolor,fancyhdr,titlesec}
\usepackage{newtxtext,newtxmath}
\definecolor{ink}{HTML}{132D44}
\definecolor{sea}{HTML}{076D6B}
\definecolor{mute}{HTML}{465D71}
\definecolor{pale}{HTML}{ECF5F4}
\usepackage[unicode,colorlinks=true,allcolors=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The largest zero of the matching polynomial: a uniform finite-size bound and an Airy limit for random regular graphs},pdfauthor={Mingzhe Sheng},bookmarksnumbered=false,hypertexnames=false}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height 0.6pt\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{7pt}{8pt}
\newcommand{\lead}[1]{\par\textbf{\color{sea}#1}\enspace}

\newcommand{\finishpf}{\unskip\nobreak\hfill\textcolor{sea}{\rule{.58em}{.58em}}}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\T}{\mathcal T}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}

\newcommand{\rref}[2]{\href{#1}{#2}}
\newcommand{\refentry}[2]{\par\hangindent=5.1em\hangafter=1\makebox[5.1em][l]{\bfseries\color{sea}#1}#2\par}
\newcommand{\blk}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}\endgroup\par}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
{\color{ink}\bfseries\fontsize{21}{25}\selectfont
The largest zero of the matching polynomial\par}
\vspace{4pt}
{\large\color{sea}A uniform finite-size bound and an Airy limit for random regular graphs\par}
\medskip
{\large\bfseries Mingzhe Sheng\par}
{\small\color{mute}20 December 2026 \enspace$\cdot$\enspace Primarily AI-generated preprint\par}
\bigskip
\lead{Abstract.} Let $\lambda_m(G)$ be the largest zero of the matching polynomial of a loopless multigraph on $N$ vertices with maximum degree at most $d$, where $d\ge 3$. We prove that $N^{2/3}(2-\lambda_m(G)/\sqrt{d-1})\ge 10^{-9}$. This scale is sharp even for connected simple regular graphs of each fixed degree. For a uniform labelled simple $d$-regular graph with fixed $d$, the scaled deficit converges in mean square to $|a_1|((d-2)^2/(d(d-1)))^{2/3}$, where $a_1$ is the largest real zero of the Airy function $\operatorname{Ai}$. The same limit holds for uniform simple regular bipartite graphs with prescribed equal parts, with $N$ counting both parts. The proof represents the deficit as an energy on nonbacktracking walks and estimates the cost of a first collision with the previously visited path.

\lead{Organization.} Part I proves the uniform bound for each prescribed graph, with consequences for signings and covers. Part II constructs examples for every admissible order and degree and establishes the cycle estimates. Part III proves the limit theorem, including convergence in mean square. Appendix A gives an elementary proof of the spectral gap used in Part III. Sections, equations and theorem numbers are local to each part.

{\small\color{mute}\textbf{Provenance.} The submitting contributor directed the research project and requested successive rounds of review and revision. OpenAI Codex agents developed the mathematical arguments, wrote the manuscript and performed internal reviews. Python scripts check finite identities and examples. They do not certify the asymptotic arguments. No formal verification or external peer review is claimed.\par}

\bigskip
{\large\bfseries\color{ink}Contents\par}
\setcounter{tocdepth}{0}
\makeatletter\@starttoc{toc}\makeatother
\medskip
{\small\color{mute}Supplementary material. The source archive includes two Python programs. The file \texttt{anc/verify.py} tests finite instances of the matching recurrence and window estimates. The file \texttt{anc/check\_edge.py} checks walk and energy identities used for the random graph limit.\par}
\setcounter{tocdepth}{2}
\newcommand{\division}[3]{\clearpage\phantomsection\addcontentsline{toc}{part}{#1. #2}\setcounter{section}{0}\setcounter{equation}{0}\fancyhead[L]{\footnotesize\sffamily\color{mute}#3}\noindent{\sffamily\small\bfseries\color{sea}#1\par}\smallskip{\Large\bfseries\color{ink}#2\par}\medskip}
\division{Part I}{A uniform bound for finite graphs}{I \enspace / \enspace FINITE GRAPHS}
\section{Main result}
Let $G$ be a finite loopless multigraph with $N\ge1$ vertices. Count parallel edges separately. With $m_j(G)$ the number of matchings of size $j$ and $m_0=1$, put
\[
 \mu_G(x)=\sum_{j=0}^{\lfloor N/2\rfloor}(-1)^j m_j(G)x^{N-2j},
 \qquad \lambda_{\rm m}(G)=\max\{x\in\mathbb R:\mu_G(x)=0\}.
\]
The classical Heilmann--Lieb theorem [HL] gives real-rootedness and the upper bound $2\sqrt{d-1}$. We quantify the deficit in terms of the order and the degree bound alone.
\blk{\textbf{\color{ink}Theorem 1.}\quad
For every integer $d\ge\max\{3,\Delta(G)\}$,
\[
 \boxed{\displaystyle\lambda_{\rm m}(G)\le
 \sqrt{d-1}\left(2-\frac{10^{-9}}{N^{2/3}}\right).}
\]
Put $n=2N$, $q=d-1$ and $t=2\lceil8\log_q n\rceil$. The quantity subtracted from $2$ can also be taken to be $1/(1000\,n^{2/3}t^2)$. One may use the larger of the two corrections.}
\lead{Strategy.}
Write $\mathcal{E}$ for the normalized shift energy. Small energy produces simple path segments of length $h\asymp\mathcal{E}^{-1/2}$. A spectral estimate forces return mass of order $h^2/n$ on these segments. Once direct traversals are removed, we bound the averaged mass by $O(h\mathcal{E})$. Balancing the two scales gives the exponent $2/3$. The key is to keep the latter bound independent of the walk length $t$.

\section{From matching roots to shift energy}
\lead{The path tree.}
Fix $o$. The vertices of $\T_o$ are paths starting at $o$ with no repeated vertex, rooted at the path of length zero. A child appends one edge. Let $A_o$ denote its adjacency matrix and $\delta_o$ the unit vector at its root. The path-tree method of Godsil [G] gives
\begin{equation}
 \frac{\mu'_G(x)}{\mu_G(x)}
 =\sum_{o\in V(G)}\frac{\mu_{G-o}(x)}{\mu_G(x)}
 =\sum_{o\in V(G)}\langle\delta_o,(xI-A_o)^{-1}\delta_o\rangle .
 \label{eq:res}
\end{equation}
The first identity marks an unmatched vertex. For the second, split matchings according to the edge used at $o$, if any. This gives
\[
 \frac{\mu_{G-o}(x)}{\mu_G(x)}
 =\left(x-\sum_{e=ov}\frac{\mu_{G-o-v}(x)}{\mu_{G-o}(x)}\right)^{-1}.
\]
The sum runs over edges. The Schur complement at the root gives the same recursion, proving the identity by induction. Every zero gives a pole on the left. The residues on the right are nonnegative, and every tree's top eigenvalue has positive weight at its root by Perron positivity. Thus all roots are real and $\lambda_{\rm m}(G)=\max_o\lambda_{\max}(A_o)$.
\lead{Regular completion and shift.}
Take two copies of $G$ and join corresponding vertices by $d-\deg_G(v)$ parallel edges. This produces a $d$-regular graph $H$ on $n=2N$ vertices. In its tree of nonbacktracking walks from $o$, only immediate reversal of the very same edge is forbidden. The root has $d$ children, every other node $q=d-1$. Call paths in $\T_o$ valid. The operator $U$ copies the value at each node to each child divided by the square root of the number of children, and puts zero at the root. It is an isometry.
\lead{Energy comparison.}
Extend a nonnegative unit Perron vector $f$ of $A_o$ by zero. Write $f_j$ for its restriction to level $j$, with $f_0$ a scalar. Set $\eps=2-\lambda_{\max}(A_o)/\sqrt q$ and $\alpha=\sqrt{d/q}$. For $j\ge1$, bound $2\norm{f_j}^2-2\langle Uf_j,f_{j+1}\rangle$ below by $\norm{f_j}^2-\norm{f_{j+1}}^2$ and telescope. Hence
\[
 \eps\ge2f_0^2-2\alpha f_0\norm{f_1}+\norm{f_1}^2
 \ge(2-\alpha^2)f_0^2\ge f_0^2/2 .
\]
Replace $f_0$ by $\alpha f_0$ and normalize the resulting vector to $g$. This corrects the root edge weights. Expanding gives
\begin{equation}
 \mathcal{E}:=\norm{Ug-g}^2
 =\frac{\eps+2(\alpha^2-1)f_0^2}{1+(\alpha^2-1)f_0^2}
 \le 3\eps,\qquad
 \mathcal{E}\ge \frac{2}{N^2}=\frac8{n^2}.
 \label{eq:energy}
\end{equation}
In fact $2\langle Ug,g\rangle=(2-\eps)/(1+(\alpha^2-1)f_0^2)$. The final bound uses disjointness of the supports of $g$ and $U^Ng$, together with $\norm{U^Ng-g}\le N\sqrt{\mathcal{E}}$.

\section{Nonbacktracking kernels and ancestral segments}
\lead{Walks with a free first step.}
Let $K_\ell(x,y)$ be the probability of ending at $y$ after $\ell$ nonbacktracking steps from $x$, choosing uniformly among all $d$ first edges and then among the $q$ admissible continuations. Let $B$ be the adjacency matrix of $H$ and $D_\ell=dq^{\ell-1}$. Counting by the last edge gives $D_\ell K_\ell=p_\ell(B)$, where
\[
 p_1(x)=x,\qquad p_2(x)=x^2-d,\qquad
 p_\ell(x)=xp_{\ell-1}(x)-qp_{\ell-2}(x)\quad(\ell\ge3).
\]
At step two there are $d$ immediate returns to remove. Later each prefix of length $\ell-2$ allows $q$ choices of an edge followed by its forbidden reversal. In terms of Chebyshev polynomials $U_j$ of the second kind, for $\ell\ge2$,
\[
 p_\ell(x)=q^{\ell/2}\big[U_\ell(y)-q^{-1}U_{\ell-2}(y)\big],
 \qquad y=x/(2\sqrt q).
\]
For even $t$ the bracket is nonnegative when $|y|\ge1$ by parity and $U_j(\cosh u)=\sinh((j+1)u)/\sinh u$, including the limiting endpoints. For $|y|\le1$, use $|U_j(y)|\le j+1$. Since $K_t\one=\one$, splitting off the constant vector gives
\begin{equation}
 K_t\succeq n^{-1}\one\one^\top-\eta I,\qquad
 \eta=(t+1)q^{-t/2}\le(t+1)n^{-8}.
 \label{eq:kernel}
\end{equation}
This quadratic-form bound requires no connectivity. For $n\ge4$, $t+1\le30\log n$, so $\eta+2q^{-t}\le1/(16n)$. Unsubscripted logarithms are natural.
\lead{Continuations of a given path.}
For a valid path $u$, let $F_\ell(u)$ be the probability that an $\ell$-step continuation in the walk tree leaves the valid subtree, either by leaving $G$ or by repeating a vertex. Descendants at a fixed displacement have unique ancestors, and $g$ vanishes on invalid paths. Thus
\begin{equation}
 \sum_u g(u)^2 F_\ell(u)\le\norm{U^\ell g-g}^2\le\ell^2\mathcal{E} .
 \label{eq:fail}
\end{equation}
\lead{Weights on ancestors.}
Set $h=\lfloor1/(6\sqrt{\mathcal{E}})\rfloor$. We will use the construction only when $h\ge2t$. Take the pointwise minimum $w=\min_{0\le j\le3h}U^jg$. Bounding $g-w$ by the sum of the absolute successive differences gives $\norm{g-w}\le3h\sqrt{\mathcal{E}}\le1/2$, whence $1/4\le\sum_z w(z)^2\le1$.

If $w(z)>0$, then $z$ is valid and has depth at least $3h$. Write $z_i$ for its ancestor $i$ steps back and $v_i$ for that ancestor's endpoint. Since $w\le U^ig$ and each ancestor distributes its squared weight among its descendants, for every nonnegative $f$,
\begin{equation}
 \sum_z w(z)^2 f(z_i)\le \sum_u g(u)^2f(u)\qquad(0\le i\le3h).
 \label{eq:dom}
\end{equation}

\linespread{1.025}\selectfont
\section{Separating direct traversals from returns}
For a given $z$ let $S_m=(v_0,\ldots,v_{m-1})$, retaining its specified edges. Call a walk direct if it follows exactly the intervening edges of this segment in order, in either direction. Define
\[
 B_\ell(S_m)=\sum_{0\le i,j<m}
 \left(K_\ell(v_i,v_j)-\frac{\one_{\{|i-j|=\ell\}}}{D_\ell}\right).
\]
This sums the nondirect probabilities over starting positions. We use the same counting lemma twice. The second use charges only continuations ending at specified ancestors.
\lead{Lemma 2.}
Take $m\le2h$, $1\le\ell\le2t$ and $0\le\nu(z)\le w(z)^2$. Suppose for each $1\le s\le\ell$ the probabilities of the following continuation events, summed over $z$ with weights $\nu(z)$, are each at most $L$.
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
\item For each $0\le i<m+\lfloor\ell/2\rfloor$, continue $s$ steps from $z_i$ and end at $v_i$.
\item For each $0\le i<m$, continue $s$ steps from $z_i$ and end in $\{v_{i+1},\ldots,v_{m-1}\}$.
\end{itemize}
Then
\begin{equation}
 \sum_z\nu(z) B_\ell(S_m)\le 13mL .\label{eq:count}
\end{equation}
\lead{Proof.}
Let $R_s(i)=K_s(v_i,v_i)$ and let $C_s(i)$ denote the first continuation probability. A closed walk whose forward or reverse order can continue $z_i$ contributes to a class of mass at most $2C_s(i)$. Otherwise both end edges are the incoming edge of $z_i$. Strip them to obtain a return from $v_{i+1}$. Thus
\[
 R_s(i)\le 2C_s(i)+q^{-2}R_{s-2}(i+1) \quad (s\ge3).
\]
The coefficient is $D_{s-2}/D_s$. For $s=1,2$ there is no stripping term. Iteration bounds the weighted return mass for each $i<m$ by $2L/(1-q^{-2})\le3L$.
\par\smallskip
\centerline{\includegraphics[width=.92\linewidth]{walks.pdf}}
{\small\color{mute}Fig. 1.\quad Indices increase towards the root. A leaves early. B reaches the target and returns.\par}
\smallskip
Fix $i$ and sum over $j>i$. In A the walk first follows $a<\min\{j-i,\ell\}$ prescribed edges. At departure it avoids the reverse of the incoming edge of $z_{i+a}$, so its suffix is an allowed continuation. Dropping any extra restriction at the join only increases the count. Distinct targets are charged together to the second event, at cost $q^{\ell-a}/D_\ell\le q^{-a}$. Summing over $a$ costs at most $2L$.

In B the walk reaches $v_j$ directly, then returns in $\ell-j+i>0$ steps, at cost at most $q^{-(j-i)}R_{\ell-j+i}(j)$. Summing costs at most $3L$. Reversal accounts for the other order, giving $3L+2(2L+3L)=13L$ per position.\finishpf

\linespread{1.14}\selectfont
\section{A first estimate and the selection of segments}
Continue to assume $h\ge2t$. Both events in Lemma 2 require revisiting a vertex. By \eqref{eq:fail} and \eqref{eq:dom}, we may take $\nu=w^2$ and $L=\ell^2\mathcal{E}$. Hence
\begin{equation}
 \sum_z w(z)^2 B_\ell(S_m)\le13m\ell^2\mathcal{E}
 \qquad(m\le 2h,\ 1\le\ell\le2t).
 \label{eq:first}
\end{equation}
Conversely, regard $S_h$ as a set of vertices and apply \eqref{eq:kernel} to its indicator. At most $2h$ direct traversals have length $t$, each of probability $D_t^{-1}\le q^{-t}$. Thus for each $z$,
\begin{equation}
 B_t(S_h)\ge\one_{S_h}^\top K_t\one_{S_h}-2h q^{-t}
 \ge \frac{h^2}n-h(\eta+2q^{-t})\ge \frac{h^2}{2n}.
 \label{eq:lower}
\end{equation}
Here $n\ge4$ in the last step. The result for $N=1$ is immediate.
\lead{The explicit estimate with a logarithmic loss.}
If $\mathcal{E}>1/(144t^2)$, the second bound in the theorem follows at once from \eqref{eq:energy}. Otherwise $h\ge2t$ and $h\ge1/(12\sqrt{\mathcal{E}})$. Weighting \eqref{eq:lower} by $w^2$ and using \eqref{eq:first} gives
\[
 \frac{h^2}{8n}\le 13ht^2\mathcal{E},\qquad
 n\mathcal{E}^{3/2}\ge\frac1{1248\,t^2}.
\]
Since $\eps\ge\mathcal{E}/3$ and $3\cdot1248^{2/3}<1000$, this implies $\eps\ge1/(1000\,n^{2/3}t^2)$.
\lead{Removing the length factor.}
For the rest of the proof suppose, to the contrary, that
\begin{equation}
 \mathcal{E} n^{2/3}\le10^{-8}.\label{eq:contr}
\end{equation}
Since $\mathcal{E}\ge8/n^2$, we have $n\ge(8\cdot10^8)^{3/4}>10^6$. Thus $h\ge1/(12\sqrt{\mathcal{E}})\ge10^4n^{1/3}/12>2t$, using $t+1\le30\log n$ and monotonicity of $n^{1/3}/\log n$ in this range.

Write $S=S_{2h}$. We call this segment good if
\[
 B(S):=\sum_{\ell=1}^{2t}B_\ell(S)\le b,\qquad
 b:=1664\,ht^3\mathcal{E} .
\]
By \eqref{eq:first} and $\sum_{\ell=1}^{2t}\ell^2\le8t^3$, the weighted sum of $B(S)$ is at most $208ht^3\mathcal{E}$. Discarding all other paths loses at most $1/8$ in mass. For the retained weights we have
\begin{equation}
 \nu(z)=w(z)^2\one_{\{S_{2h}\ \mathrm{good}\}},\qquad
 \sum_z\nu(z)\ge\tfrac18,\qquad b\le 278\cdot10^{-4}t^3n^{-1/3}.
 \label{eq:good}
\end{equation}
The last inequality uses $h\le1/(6\sqrt{\mathcal{E}})$ and \eqref{eq:contr}. The longer segment $S_{2h}$ gives room for stripping return walks. The lower bound will only be needed on $S_h$.

\section{Endpoint collisions of two walks}
For a good segment $S$ and any $y\in V(H)$ set $p_r(y,S)=\sum_{v\in S}K_r(y,v)$. Write $P_r=\max_{y,S}p_r(y,S)$ and $P_0=1$. The goal is a summability bound independent of $t$.
\lead{Lemma 3.}
For $1\le r\le t$,
\begin{equation}
 P_r^2\le(4r+2)(q^{-r}+b),\qquad
 \sum_{j=0}^t\sqrt{P_j}\le3000 .
 \label{eq:collision}
\end{equation}
\lead{Proof.}
Run two independent $r$-step nonbacktracking walks from $y$ with free first steps. They coincide edge by edge with probability $1/D_r\le q^{-r}$. Otherwise let $a<r$ be the length of their longest common prefix. Reverse the remaining part of the first walk and append the remaining part of the second. This gives a nonbacktracking walk of length $2(r-a)$. The two edges at the split differ, even if they are parallel. 

Suppose both endpoints lie in $S$. If the joined walk is nondirect, the common prefix and that walk uniquely recover the ordered pair. Put $c_0=1$ and $c_a=D_a$ for $a\ge1$. For each $a$ the probability of such pairs is at most
\[
 \frac{c_a D_{2(r-a)}}{D_r^2}B_{2(r-a)}(S)
 \le q^{-a} B_{2(r-a)}(S).
\]
The ratio is $q/d$ at $a=0$ and $q^{-a}$ otherwise. The lengths $2(r-a)$ are distinct, so the total is at most $b$. If the endpoints coincide, a nonempty joined walk cannot be direct. Writing $x_i=K_r(y,v_i)$ gives the joint collision bound
\begin{equation}
 \sum_{i=0}^{2h-1}x_i^2\le q^{-r}+b .
 \label{eq:l2}
\end{equation}
For a direct joined walk the endpoint indices satisfy $|i-j|\le2r$. Summing $2x_ix_j\le x_i^2+x_j^2$ over these pairs, we obtain
\[
 p_r(y,S)^2\le q^{-r}+b+\sum_{|i-j|\le2r} x_i x_j
 \le q^{-r}+b+(4r+1)\sum_i x_i^2.
\]
This proves the first claim by \eqref{eq:l2}. Write $x=\log n$. For $x\le100$ use $P_j\le1$ and $t+1\le30x$. Otherwise the first claim and $q\ge2$ give
\[
 \sum_{j=0}^t\sqrt{P_j}\le
 1+2\sum_{j\ge1}(j+1)2^{-j/4}+2(t+1)^{5/4} b^{1/4}.
\]
Since $2^{-1/4}<0.841$, the series is less than $40$. By \eqref{eq:good},
\[
 (t+1)^{5/4} b^{1/4}\le (278\cdot10^{-4})^{1/4}(30x)^2 e^{-x/12}<1000 .
\]
The middle expression decreases for $x\ge100$. At $100$ use $(0.0278)^{1/4}<0.41$ and $e^{100/12}>4000$. Thus the total is below $3000$.\finishpf

\section{Targeted returns and completion of the proof}
\lead{Lemma 4.}
For each valid path $u$ of positive depth choose a subset $A(u)$ of its vertices contained in some good segment. Empty sets are allowed and we take the empty set at the root. Let $Q_\ell(u)$ be the probability that a nonbacktracking continuation from $u$ ends in $A(u)$ after $\ell$ steps. Then
\begin{equation}
 \sum_{u}g(u)^2 Q_\ell(u)\le 18\,000\,000\,\mathcal{E}
 \qquad (1\le\ell\le t).
 \label{eq:projection}
\end{equation}
\lead{Proof.}
On the walk tree let $\Pi$ project onto nodes whose ancestor $\ell$ steps up is a valid path $u$ and whose current endpoint belongs to $A(u)$. Every retained walk repeats a vertex, so $\Pi g=0$. The left side of \eqref{eq:projection} is exactly $\norm{\Pi U^\ell g}^2$.

Fix $0\le r<\ell$. Among the $r$-step descendants of any node, all retained descendants share the same $u$, determined by moving $\ell-r$ levels up from that node. Thus the target is fixed before taking the probability over descendants. Conditioning on an incoming edge changes the first-step density by at most $d/q\le2$. Even if the intermediate node is invalid, at most a fraction $2P_r$ of the squared descendant weight is retained. The bound for $r=0$ is immediate.

Put $a=Ug-g$. The descendant sets at this displacement are disjoint, so $\norm{\Pi U^ra}\le\sqrt{2P_r}\norm a$. Telescoping and Lemma 3 give
\[
 \norm{\Pi U^\ell g}
 =\left\|\Pi\sum_{r=0}^{\ell-1}U^ra\right\|
 \le\sqrt{2\mathcal{E}}\sum_{r=0}^{\ell-1}\sqrt{P_r}
 \le3000\sqrt{2\mathcal{E}}.
\]
Squaring proves the claim.\finishpf

\lead{Second application of Lemma 2.}
Use $m=h$, $\ell=t$ and the weights $\nu$ of \eqref{eq:good}. For the first event take $A(u)$ to be the endpoint singleton. For the second, for each fixed $i<h$ take the $h-1-i$ vertices immediately preceding the endpoint of $u$. In either definition use the empty set if the vertices are unavailable or they lie in no common good segment.

Whenever $\nu(z)>0$ all required vertices lie in $S_{2h}$, since stripping only uses indices below $h+t$. The targets depend solely on the ancestor, so \eqref{eq:dom} and Lemma 4 apply in sequence. Taking $L=18\,000\,000\,\mathcal{E}$ and using \eqref{eq:lower} and $\sum\nu\ge1/8$, we get
\[
 \frac{h^2}{16n}\le13h\cdot18\,000\,000\,\mathcal{E},\qquad
 n\mathcal{E}^{3/2}\ge\frac{1}{16\cdot12\cdot13\cdot18\,000\,000}>10^{-12}.
\]
This contradicts \eqref{eq:contr}. By \eqref{eq:energy}, $\eps>10^{-8}/(3(2N)^{2/3})>10^{-9}N^{-2/3}$. Apply \eqref{eq:res} over all choices of the root to finish Theorem 1.\finishpf

\section{Sharpness and spectral consequences}
\lead{Proposition 5. Complete graphs.}
Set $d=N-1$. As $N\to\infty$,
\[
 2-\frac{\lambda_{\rm m}(K_N)}{\sqrt{N-2}}=\Theta(N^{-2/3}).
\]
Take $L=\lfloor N^{1/3}\rfloor$. In a path tree of $K_N$, a node at depth $j<L$ has $N-1-j\ge N-L$ children. Thus the tree contains a complete $(N-L)$-ary tree of height $L$. On the normalized level indicators the adjacency operator of that subtree is a path matrix with off-diagonal entries $\sqrt{N-L}$. Its sine eigenvector and \eqref{eq:res} give
\[
 \lambda_{\rm m}(K_N)\ge2\sqrt{N-L}\cos\frac{\pi}{L+2}.
\]
After division by $\sqrt{N-2}$ the two losses are $O(L/N)$ and $O(L^{-2})$. Theorem 1 gives the reverse bound. This proves sharpness uniformly when the degree may vary with $N$.\finishpf
\lead{Corollary 6. Signings.}
Let $G$ be simple. Assign each edge a sign $s_e\in\{-1,1\}$, using the same sign in both symmetric entries of the adjacency matrix $A_s$. There exists a signing such that
\[
 \lambda_{\max}(A_s)\le\sqrt{d-1}\left(2-10^{-9}N^{-2/3}\right).
\]
The mean characteristic polynomial under independent uniform signs is $\mu_G$. In the determinant expansion any permutation cycle of length at least three leaves an edge sign to the first power, which averages to zero. By [MSS, Theorems 3.6, 4.4 and 5.2], some signing has largest eigenvalue at most the largest zero of this average. Apply Theorem 1.\finishpf
\lead{Corollary 7. Covers of prescribed degree.}
For any simple base graph $G$ and integer $r\ge2$ there is an $r$-sheeted cover with largest new eigenvalue satisfying
\[
 \lambda_{\max}^{\rm new}\le
 \sqrt{d-1}\left(2-10^{-9}\big((r-1)N\big)^{-2/3}\right).
\]
The new spectrum is the spectrum on the orthogonal complement of functions constant on each fiber. For a connected base apply [HPS, Theorems 1.8, 1.10 and Fact 2.13] to the standard representation of $S_r$. Its dimension is $r-1$. Thus one can bound the largest new eigenvalue by the largest zero of the mean matching polynomial of $(r-1)$-sheeted covers under the distribution in [HPS].

Each graph in that average has $(r-1)N$ vertices and degree at most $d$. By Theorem 1 every monic polynomial in the average is positive to the right of the stated bound, hence so is their mean. For a disconnected base take the disjoint union of choices on components, whose orders are at most $N$.\finishpf

\section{Scope and related work}
\lead{Two-sided bounds for bipartite graphs.}
If $G$ is bipartite, conjugation by the diagonal matrix that is $+1$ on one side and $-1$ on the other negates its signed adjacency matrix. On a cover this transformation preserves the fiber-constant subspace and its orthogonal complement. Thus the relevant spectra in Corollaries 6 and 7 are symmetric about zero, so the bounds also control the respective operator norms. For general graphs we only control the upper edge. Corollary 7 gives no bound on the old eigenvalues inherited from the base and makes no connectivity claim for the cover.
\lead{Quantifiers and comparisons.}
Cohen and Maor [CM] also obtain a spectral improvement on the scale $\sqrt d\,N^{-2/3}$ in their existence result for regular graphs. Their theorem selects a graph and treats its adjacency spectrum. Here the matching-root bound holds for each prescribed graph. Interlacing then selects a signing or a cover. The scale is shared, while the polynomials being bounded and the objects one may choose differ.
\lead{Sharpness at fixed degree.} Part II shows that the exponent is sharp even with the degree fixed. Part III determines the typical asymptotic constant for two random graph models. The best universal constant in Theorem 1 remains open.

\division{Part II}{Regular graphs, constructions and short cycles}{II \enspace / \enspace REGULAR GRAPHS}
\emph{Extension to the finite-order bound. All graphs in this part are simple unless a configuration is being paired. The number of vertices is always the total order, also in the bipartite model.}

\section{Statements}

Let $q=d-1$, $d\ge3$, let $\lambda_m(G)$ be the largest zero of the matching polynomial, and put
\[
 \delta(G)=2-\lambda_m(G)/\sqrt q,\qquad h=N^{1/3},\qquad \beta=(d-2)/d.
\]
Consider either uniform labelled model on $N$ vertices.

\begin{itemize}
\item Simple $d$-regular graphs, with $Nd$ even and $N\ge d+1$.
\item Simple $d$-regular bipartite graphs, with two specified parts of size $N/2\ge d$.
\end{itemize}

Write $a_1<0$ for the largest real zero of the Airy function $\operatorname{Ai}$. We first bound the scaled deficit from above, then give a construction uniform in the degree.

\textbf{Theorem 1.} For each fixed $d\ge3$ and each $\epsilon>0$, in either model the probability that $G$ is connected and
\[
 N^{2/3}\delta(G)\le |a_1|\beta^{2/3}+\epsilon
\]
tends to one through the admissible orders. This also holds with the distribution conditioned on connectivity.

\textbf{Theorem 2.} In either model, for every admissible pair $(N,d)$ there exists a connected graph satisfying
\[
 10^{-9}\le N^{2/3}\delta(G)\le 2048 .
\]
The lower bound holds for every graph in either model by Theorem 1 of Part I. Thus even the minimum deficit over connected simple regular graphs, or over their bipartite subclass, has order $N^{-2/3}$ uniformly. The numerical upper constant in Theorem 2 is deliberately coarse. The sharper one-sided bound in Theorem 1 does not identify the limiting constant for the largest root.

\section{From survival to the root}

Fix a regular graph. Start a nonbacktracking walk from a uniform vertex, choose its first edge uniformly and then choose uniformly among the $q$ forward edges. Write $s_j$ for the probability that the first $j$ edges form a vertex-simple path, $s_0=1$, and $\Delta_j=s_j-s_{j+1}$. For a random graph one may also average these probabilities over the graphs. The following inequality holds for the given graph, or for \textbf{some} graph in the support in the averaged version. Use any $L\ge1$ and real $w_0,\dots,w_{L+1}$ with $w_0=w_{L+1}=0$ and positive denominator.
\[
 \delta(G)\ \le\
 \frac{\displaystyle\sum_{j=0}^L s_{j+1}(w_j-w_{j+1})^2+
       \sum_{j=1}^L\Delta_j w_j^2}
      {\displaystyle\sum_{j=1}^L s_j w_j^2}. \tag{1}
\]

Indeed take the disjoint union of the path trees over all roots. Its adjacency spectral radius equals $\lambda_m(G)$. To recall the proof, the deletion recursion gives the diagonal resolvent of each tree at its root $o$ as $\mu_{G-o}/\mu_G$, where $\mu$ denotes the matching polynomial. This follows by removing the root and applying the Schur complement to the subtrees. Sum over $o$ to get $\mu_G'/\mu_G$ by counting unmatched vertices. The largest spectral radius of the trees is a pole with strictly positive residue by the positive top eigenvector in that tree. The diagonal resolvents have nonnegative residues, so the pole persists. Conversely every matching root is a pole of the sum.

Set the value at each path of length $1\le j\le L$ to $w_j/\sqrt{d q^{j-1}}$ and zero elsewhere. At depth $j$ there are $N d q^{j-1}s_j$ paths. After division by $N$ the norm squared is the denominator in (1), and the adjacency quadratic form divided by $N\sqrt q$ is $2\sum_{j=1}^{L-1}s_{j+1}w_j w_{j+1}$. Subtraction from twice the squared norm gives (1), including its last endpoint. This calculation is linear in all counts before division, so averaging selects a graph by the norm-weighted mean. Graphs with zero trial norm contribute zero.

\section{Uniform construction by switchings}

The connected models are nonempty. Use offsets $\pm1,\ldots,\pm\lfloor d/2\rfloor$ on the cyclic group and, for odd $d$, the antipodal matching. In the bipartite case use the offsets $0,\ldots,d-1$ from the left part to the right part. Sample uniformly subject to connectivity.

For $N\ge32^3$ put $L=\lfloor h\rfloor$. We claim that
\[
 \Delta_j\le 24j/N\quad (1\le j\le L). \tag{2}
\]
If $d>N/16$, at most $j-1$ forward neighbors of a surviving walk can cause a repeat, and $q\ge2d/3$. Otherwise condition on a specific surviving prefix $v_0,\ldots,v_j=x$. The conditional graph is uniform among the connected graphs containing the prefix since each such graph assigns it the same probability. A repeat requires an edge $xy$ with $y\in\{v_0,\ldots,v_{j-2}\}$.

For each compatible graph with $xy$ choose an oriented edge $ab$ and replace $xy,ab$ by $xa,yb$. In the bipartite case take $a$ opposite $x$. Exclude prefix edges, edges incident to $x,y$, and choices with $a$ adjacent to $x$ or $b$ adjacent to $y$. There are at least
\[
 dN/2-2j-4d-2d^2\ \ge\ dN/4
\]
choices in either model. Removing $xy$ preserves connectivity since the prefix remains. If removing $ab$ next disconnects the graph, $x,y$ are in one component and the two new edges reconnect the components. The inverse operation has at most $q(d-r_y)$ choices of the two non-prefix edges at $x,y$, where $r_y$ is the number of prefix edges at $y$. Each such pair recovers the forward data. The resulting upper bound on the conditional probability of $xy$ is $4q(d-r_y)/(dN)$. Divide by $q$ for the next step and sum over $y$ to prove (2).

Now $s_L\ge1-12L^2/N\ge1/2$. With $w_j=\sin(\pi j/(L+1))$ the unweighted difference quotient is $2-2\cos(\pi/(L+1))\le\pi^2/h^2$. By (1) the deficit for some connected graph is at most $2(\pi^2+24)/h^2$. For smaller orders use $\delta\le2$. This proves Theorem 2.

\section{A deterministic cycle criterion}

Let $C_k$ count simple cycles of length $k$ with a marked initial vertex and orientation, so each unoriented cycle counts $2k$ times. Define $b_k=C_k/q^k$ and $B_j=\sum_{k=3}^j b_k$. For every simple regular graph
\[
 \Delta_j \le \frac{q}{dN} b_{j+1}+\frac{\beta}{N} B_j \qquad(j\ge2). \tag{3}
\]
A first repeat at time $j+1$ closes a simple cycle. If it starts at time zero, its probability is $C_{j+1}/(Ndq^j)$. For a cycle starting at a positive time, discard all earlier simplicity constraints except that the incoming edge at its start differs from both incident cycle edges. A uniform directed edge remains uniform after every nonbacktracking step. There are $d-2$ allowed incoming edges for each oriented cycle with specified start and the probability of following its $k$ steps is $q^{-k}$. Summation gives (3).

Suppose along a graph sequence that, for every fixed $R>0$,
\[
 \max_{3\le j\le Rh} (B_j-j)_+=o(h). \tag{4}
\]
Then $\limsup h^2\delta(G)\le |a_1|\beta^{2/3}$ for fixed $d$. The same implication holds in probability if the errors in (4) are $o_{\mathbb P}(h)$. Indeed (3) implies $s_j=1-O_R(h^2/N)$ on that range. For any nonzero compactly supported continuously differentiable function $\phi$ on $[0,\infty)$ with $\phi(0)=0$, set $w_j=\phi(j/h)$, taking $R$ beyond its support and $L=\lfloor Rh\rfloor$. The denominator is $h(\int\phi^2+o(1))$. The first numerator in (1) is at most $h^{-1}(\int|\phi'|^2+o(1))$. The initial-cycle term of (3) contributes only $O_R(h/N)$, whereas the other term is at most $h^{-1}(\beta\int x\phi^2+o(1))$. Hence
\[
 \limsup h^2\delta(G)\le
 \frac{\int_0^\infty (|\phi'|^2+\beta x\phi^2)\,dx}{\int_0^\infty \phi^2\,dx}. \tag{5}
\]
In the probabilistic assertion, each fixed trial function gives the corresponding upper estimate with an error tending to zero in probability.

Use $g(x)=\operatorname{Ai}(\beta^{1/3}x+a_1)$. It vanishes at zero, decays exponentially at infinity together with its derivative and solves $-g''+\beta xg=|a_1|\beta^{2/3}g$. Integrating by parts and cutting off smoothly between $R$ and $R+1$ gives trial quotients approaching $|a_1|\beta^{2/3}$. The Airy facts used here are in the NIST DLMF, \href{https://dlmf.nist.gov/9.2}{\S{}9.2}, \href{https://dlmf.nist.gov/9.7}{\S{}9.7} and \href{https://dlmf.nist.gov/9.9}{\S{}9.9}. Only a single sufficiently accurate cutoff is needed for any prescribed $\epsilon$.

\section{A second moment up to the required scale}

Here $d$ is fixed. Use the configuration model with $d$ labelled half-edges per vertex. In the ordinary case pair uniformly, in the bipartite case match the half-edges on opposite sides uniformly. Write $n=N$ or $N/2$ respectively. For $k\ge3$ let $\gamma_k=1$ in the ordinary case, and $\gamma_k=2$ for even $k$ and $0$ for odd $k$ in the bipartite case. Cycles now specify their half-edges. For every fixed $R$ and $3\le k\le Rh+1$,
\[
 \mathbb E b_k=\gamma_k(1+O_R(k^2/n)),\qquad
 \mathbb E(b_k-\gamma_k)^2=O_R(k^2/n+k/q^k). \tag{6}
\]
Implicit constants may depend on $d$. Here are details to handle the growing cycle lengths.

A prescription of $m\le2k$ distinct compatible pairs has probability
\[
 \prod_{i=0}^{m-1}(dn-2i-1)^{-1}
 \quad\text{or}\quad
 \prod_{i=0}^{m-1}(dn-i)^{-1},
\]
respectively, hence $(dn)^{-m}(1+O_R(k^2/n))$. The number of ordered distinct vertex sequences is $(n)_k$ or $\gamma_k(n)_{k/2}^2$ at admissible lengths, where $(n)_r$ denotes a falling factorial. There are $(dq)^k$ choices of incident half-edges. This proves the first estimate.

Condition on a fixed cycle $F$ of length $k$ with prescribed pairs. Count the oriented, based second cycles. If no paired edge is shared, their conditional mean is at most
$\gamma_k n^k(dq)^k(dn)^{-k}(1+O_R(k^2/n))$.
This upper bound allows shared vertices and counts extra choices before excluding half-edge conflicts. If the paired edges coincide entirely, the count is $2k$.

Otherwise let the common paired edges form $r\ge1$ maximal runs in the cyclic order of the second cycle, of lengths $\ell_1,\dots,\ell_r\ge1$, with sum $s<k$. These runs occupy $s+r$ distinct vertices. For each list of lengths, there are at most $k^r$ choices for their starting positions (use increasing position order, allowing wraparound), and at most $(2k)^r$ choices for their images on $F$. The other vertices have at most $n^{k-s-r}$ choices after fixing the side pattern. At each endpoint at most $q$ half-edges are available for the nonshared edge, and other unprescribed vertices have at most $dq$ choices. The $k-s$ new pairs have conditional probability at most $(dn)^{-(k-s)}(1+O_R(k^2/n))$. Thus the contribution divided by $\gamma_k q^k$, for admissible $k$, is at most
\[
 (1+O_R(k^2/n))
 \left(\frac{2k^2 q}{dn}\right)^r q^{-s}.
\]
Summing lengths independently contributes $(q-1)^{-r}$. The geometric sum over $r\ge1$ is $O_R(k^2/n)$. Consequently
\[
 \mathbb E[C_k\mid F]\le \gamma_k q^k(1+O_R(k^2/n))+2k.
\]
Sum over the first cycles with their probabilities, divide by $q^{2k}$ and use the first estimate in (6) to obtain the second one.

By Cauchy--Schwarz,
\[
 \mathbb E\sum_{k=3}^{\lfloor Rh\rfloor+1}|b_k-\gamma_k|
 = O_R\!\left(h^2/\sqrt n+1\right)=o(h).
\]
Since $\sum_{k=3}^j\gamma_k=j+O(1)$ in either case, Markov's inequality proves (4) in probability, in fact with the absolute value of $B_j-j$.

\subsection*{Conditioning and connectivity}

For completeness the conditioning here costs a bounded factor. The defects are prescribed loops and \textbf{unordered pairs} of parallel edges in the ordinary model, and only the latter in the bipartite one. Their expected counts tend to $q/2$ and $q^2/4$ in the first model, and $q^2/2$ for parallel pairs in the second. Indeed the loop count has $n\binom d2$ potential prescriptions. The double-edge count has $\binom n2\,2\binom d2^2$ or $n^2\,2\binom d2^2$ prescriptions. Use the pairing probabilities above.

For any fixed factorial moment of the total defect count, tuples on disjoint vertex sets contribute the corresponding power of the sum of these limiting means. In a compatible overlapping tuple of distinct defects, at least one component of their union contains two distinct cycles and thus has more edges than vertices. Other components have at least as many edges as vertices. There are finitely many patterns, each of order $O_d(n^{v-e})$ with $v$ vertices and $e$ prescribed pairs for fixed moment order. Their contribution tends to zero. The even and odd inclusion-exclusion bounds, followed by letting the order grow, give simplicity probability tending to $\exp(-q/2-q^2/4)$ and $\exp(-q^2/2)$, respectively. Each labelled simple graph has the same number of realizations.

Disconnection in the ordinary model has probability at most
\[
 \sum_{\substack{1\le s\le n/2\\ds\ \mathrm{even}}}
 \binom ns\,\frac{\binom{dn/2}{ds/2}}{\binom{dn}{ds}} .
\]
Indeed a set of $s$ vertices with no edges leaving it pairs internally. In the bipartite case any component has equally many vertices on each side and the bound is
$\sum_{1\le s\le n/2}\binom ns^2/\binom{dn}{ds}$.
For $s\le\eta n$ the ordinary summands are bounded by $[e(s/n)^{d/2-1}]^s$ by exposing the internal pairs successively. In the bipartite case they are at most $[e^2(s/n)^{d-2}]^s$ by exposing the internal matching. Take a fixed $\eta>0$ making each bracket at most $1/2$ throughout this range and use dominated convergence. For $\eta n\le s\le n/2$ the logarithms are $-(d/2-1)nH(s/n)+O_d(\log n)$ and $-(d-2)nH(s/n)+O_d(\log n)$ by Stirling's formula, with $H(x)=-x\log x-(1-x)\log(1-x)$. Both sums tend to zero. Conditioning on simplicity preserves connectivity with high probability and preserves (4). This finishes Theorem 1.

\section{Scope}

The survival argument provides trial functions on the path trees. The reverse inequality for the \textbf{order} uses Part I, Theorem 1. Part III obtains the limiting constant by controlling nonradial trial functions as well. The graph estimates here concern matching polynomials. They do not show optimality of the signing or covering consequences of Part I.

\division{Part III}{An Airy limit for the largest matching root}{III \enspace / \enspace THE AIRY LIMIT}
\emph{This part sharpens the one-sided estimate in Part II. All sizes $N$ count both sides of a bipartite graph.}

\section{Limit theorem}

Fix $d\ge3$, set $q=d-1$, $h=N^{1/3}$ and put
\[
 \beta=\frac{d-2}{d},\qquad \gamma=\beta(1-1/q)=\frac{(d-2)^2}{d(d-1)}.
\]
Let $G$ be a uniform simple $d$-regular graph or a uniform simple $d$-regular bipartite graph with a prescribed equal partition. For either model, through admissible orders,
\[
 \boxed{\displaystyle
 N^{2/3}\left(2-\frac{\lambda_m(G)}{\sqrt{d-1}}\right)
 \xrightarrow{\mathbb P} |a_1|\gamma^{2/3}.}                       \tag{1}
\]
Here $\lambda_m$ denotes the largest matching root and $a_1$ the largest real zero of $\operatorname{Ai}$. The convergence also holds in mean square, as proved in \S{}7. Conditioning on connectivity makes no difference. The limit is a statement about the two random graph models. It leaves open the best extremal constant for arbitrary graphs.

An isolated forbidden step can be anticipated by a trial vector before the step is taken. The cost is reduced by the reciprocal of $\sum_{r\ge0}q^{-r}$. We first prove an upper bound by explicitly anticipating every first collision. For the reverse bound we show that almost all vertices along \textbf{every} short simple path have disjoint exterior branches to sufficient depth. This allows us to charge the same cost for a mixed walk entering the old path, even for a trial vector chosen after seeing the graph.

\textbf{Relation to earlier spectral results.} The matching measure in \href{https://arxiv.org/pdf/1405.3271\#page=10}{Abért, Csikvári, Frenkel and Kun, Theorem 3.5} concerns an empirical distribution. Displacing just the largest zero changes a bounded test-function average by at most twice its sup norm divided by $N$. Thus weak convergence alone cannot locate the outer zero at the precision of (1). \href{https://eccc.weizmann.ac.il/report/2026/163/download/\#page=4}{Cohen and Maor, Theorem 1.1} give an existence bound on the adjacency spectrum at the same power of the order. The operator in our variational argument acts on simple paths.

\section{Walk representation}

Use one infinite nonbacktracking walk $(X_j)_{j\ge0}$ with uniform start and uniform forward choices, conditional on the graph. Let $\mathcal F_j$ be the history through time $j$, and let $\mathbb E$ and $\|\cdot\|_2$ refer to this walk. Say it survives through $j$ when $X_0,\ldots,X_j$ are distinct.

In the disjoint union of path trees from Part II, \S{}2, multiply a vector at every depth-$j$ path by $\sqrt{D_j}$, with $D_0=1$ and $D_j=dq^{j-1}$ for $j\ge1$. This gives real variables $F_j=\sqrt{D_j}\,v(X_0,\ldots,X_j)$ on simple histories for a tree vector $v$, measurable with respect to $\mathcal F_j$, zero on nonsurviving histories. Conversely all such variables give vectors. They vanish for $j\ge N$. Normalize $\sum_{j\ge0}\|F_j\|_2^2=1$, so the original squared norm is $N$. With $\alpha=\sqrt{d/q}$, the deficit $\delta=2-\lambda_m/\sqrt q$ is the minimum of
\[
 \mathcal E(F)=
 2\|F_0-\alpha F_1/2\|_2^2+(1-\alpha^2/2)\|F_1\|_2^2+
 \sum_{i\ge2}\|F_i-F_{i-1}\|_2^2.                                   \tag{2}
\]
Indeed the off-diagonal terms of the normalized adjacency form are $2\alpha\mathbb E F_0 F_1$ and $2\mathbb E F_{i-1}F_i$ thereafter. This proves (2) by expansion. In particular $1-\alpha^2/2>0$.

\section{An upper bound with anticipation}

Fix a nonzero real $C^1$ trial function $\phi$ supported in $[0,R)$ with $\phi(0)=0$. Use $L=\lfloor Rh\rfloor$ and $w_j=\phi(j/h)$. Assume the cycle bound (4) of Part II on this scale, which holds in probability in both models. Write $\Delta_j$ for the probability of first failure at time $j+1$. As in \S{}\S{}3--5 of Part II, or directly from its (3)--(4),
\[
 \sum_{j<L}\Delta_j=O_R(1/h),\qquad
 \sum_{j<L}\Delta_j w_j^2\le h^{-1}\left(\beta\int_0^\infty x\phi(x)^2\,dx+o(1)\right).
                                                                    \tag{3}
\]
These estimates in probability can equivalently be read on events where the error in the cycle bound divided by $h$ is bounded by a deterministic sequence tending to zero.

Fix a positive integer $K$. For a first-failure walk prefix $y$ of length $t\le L$ write $\mu(y)$ for its probability. For $t>K$ define an adapted increasing function of the current prefix as follows. If the length of its common prefix with $y$ is $s$ (put $s=-1$ for a different starting vertex), its value is $a_{t-s}$ for $s\ge t-K$, zero otherwise. Cap $s$ at $t$, so the value stays one on and after arrival at $y$. Here
\[
 a_r=\frac{\sum_{v=r}^{K-1}q^{-v}}{\sum_{v=0}^{K-1}q^{-v}}
 \quad (0\le r\le K),\qquad a_0=1,\quad a_K=0.
\]
On a history that diverges the value stays at the last common-prefix value. For $t\le K$ instead use the indicator that $y$ has already occurred. Let $H_j$ be the maximum of all these functions at time $j$ and zero. It is nondecreasing along the walk and vanishes at zero. A surviving vector is obtained by $F_j=w_j(1-H_j)$ through $L$, zero elsewhere.

Each prefix of length $t-r\ge1$ on the way to $y$ has probability $q^r\mu(y)$. Thus at the last time the expected contribution of this individual function is at most $\mu(y)\sum_{r=0}^{K-1}q^r(a_r-a_{r+1})\le K\mu(y)$, including the indicator case. It follows that $\mathbb E H_L=O_R(K/h)$. Hence the squared norm before normalization is $h(\int\phi^2+o(1))$.

At any step the squared increase of a maximum of nondecreasing functions is at most the sum of their squared increases. For a failure $y$ with $t>K$ its individual contribution to $\sum_{j=1}^L w_{j-1}^2\mathbb E(H_j-H_{j-1})^2$ is therefore bounded in the sum by
\[
 \mu(y)\sum_{r=0}^{K-1} q^r(a_r-a_{r+1})^2 w_{t-r-1}^2
 =\mu(y)\left(\frac{w_{t-1}^2}{\sum_{r=0}^{K-1}q^{-r}}+O_\phi(K/h)\right).
\]
The terms with $t\le K$ contribute at most $O_\phi(K^2/h^2)$ altogether. Expand the ordinary difference of $w_j(1-H_j)$ as $(w_j-w_{j-1})(1-H_j)-w_{j-1}(H_j-H_{j-1})$. The total absolute cross term is at most $O_\phi(h^{-1})\mathbb E H_L=O_{\phi,K}(h^{-2})$. With $F_0=0$, (2) uses just the ordinary differences starting at step one. The end at $L$ has zero weight for large orders. Equations (2)--(3) and the ordinary difference Riemann sum give the upper limit in probability
\[
 h^2\delta \ \le\
 \frac{\int|\phi'|^2+\beta(\sum_{r=0}^{K-1}q^{-r})^{-1}\int x\phi^2}
      {\int\phi^2}+o_{\mathbb P}(1).
\]
Take $K$ sufficiently large and use the smooth cutoffs of $\operatorname{Ai}(\gamma^{1/3}x+a_1)$ from Part II, \S{}4. This proves the upper side of (1).

\section{Uniform graph properties for the reverse bound}

Fix a constant $R>0$, now allowing it to be arbitrarily large. Use the integer scales
\[
 K=\lceil 8\log_q\log N\rceil,\qquad
 m=\lceil C_d\log N\rceil,\qquad B=\lceil(\log N)^2\rceil .
\]
For large orders $K<m<B=o(h)$. With probability tending to one the following properties hold simultaneously.

\textbf{Mixing.} After $m$ steps from any prescribed directed edge, each directed edge has transition probability $(1+o(1))/(Nd)$ in the ordinary model. In the bipartite model each compatible directed edge has probability $(2+o(1))/(Nd)$ and incompatible edges have zero probability. The errors are uniform.

Indeed the nontrivial adjacency eigenvalues are bounded in absolute value by $d-\eta_d$ for some fixed $\eta_d>0$ with high probability. Here one removes the constant direction and, for bipartite graphs, the alternating direction. This follows from \href{https://arxiv.org/pdf/1502.04482\#page=2}{Friedman's theorem in Bordenave, Theorem 1} and the \href{https://arxiv.org/pdf/1804.07808\#page=8}{bipartite result of Brito, Dumitriu and Harris, Theorem 4(i)} at equal degrees. A self-contained proof of the weaker fixed gap needed here is supplied in Appendix A. For clarity about nonnormality, on functions of directed edges let $P f(u,v)=\sum_{w\sim v,w\ne u}f(v,w)/q$. For a real adjacency eigenfunction $g$ of eigenvalue $\xi$, the pair $g(u),g(v)$ spans an invariant space with
\[
 Pg(u)=g(v),\qquad Pg(v)=(\xi g(v)-g(u))/q ,
\]
where the notation indicates the tail and head functions. Such spaces for orthogonal adjacency eigenfunctions are orthogonal. Their two basis functions, for nontrivial eigenvalues, have normalized inner product $\xi/d$, so the bases are uniformly conditioned. The two roots of $qz^2-\xi z+1=0$ have moduli at most a fixed $\theta<1$, by compactness and the strict spectral gap. Powers in each space are bounded by $C_d(j+1)\theta^{j-1}$ at time $j\ge1$, also for a repeated root, by triangularization in an orthonormal basis. On the orthogonal complement of all these spaces the operator is minus edge reversal divided by $q$, since outgoing and incoming sums vanish. The trivial subspaces give precisely the uniform term and, when applicable, its parity correction. An operator norm error $o(1/N)$ bounds every transition entry by that error. Choose $C_d$ large.

\textbf{Exterior branches.} For every simple path of at most $Rh$ edges, all but $o(h)$ of its internal vertices are good, uniformly. At a good vertex the $d-2$ edges off the path start complete exterior nonbacktracking trees to distance $K$, with no identifications, avoiding the path except at the root. These trees for distinct good vertices are vertex-disjoint. More precisely the unfolding up to depth $K$ is injective, with no condition on unused edges at the final frontier.

To prove the assertion use the pairing model in Part II, \S{}5. Explore a prescribed nonbacktracking walk using a start vertex and a sequence of locally numbered forward choices. Stop if it is not simple. Given a simple revealed path the unused pairs are uniform. Mark every path vertex as already discovered. Explore from all internal vertices simultaneously by exposing all branches off the path through depth $K$ in breadth-first order. Label each discovered exterior vertex by its originating root. When a newly exposed mate belongs to an already discovered vertex, stop that branch and mark as bad both its origin and the mate's origin, or the mate itself if internal to the path. Each such encounter spoils at most two roots. Skip already paired sockets. Every skipped socket that could interrupt an exploration was paired in a recorded encounter, except for parent and path edges which are excluded by construction. Thus the unmarked roots have the stated property.

There are at most $M=C_{d,R}h q^K$ exposures and, at each one, conditional encounter probability at most $C_d M/N$ in either model. For $s=\lceil h/\sqrt{\log N}\rceil$ the chance of $s$ or more encounters for that walk is at most
\[
 \binom Ms(C_d M/N)^s \le (C'_d M^2/(sN))^s=\exp(-\Omega(h\sqrt{\log N})).
\]
This uses only successive conditioning. The number of walks to try, including all lengths and local instructions, is at most $1+Nd\sum_{j\le Rh}q^j=\exp(O_{d,R}(h))$. The union bound proves the property with at most $2s$ exceptional vertices for each path. Conditioning on simplicity preserves it. When there is more than one possible choice, fix good sets deterministically as functions of the path and graph.

\section{An energy bound for hitting an old path}

Work on a fixed graph satisfying both properties. The following bound holds uniformly for every normalized array $F$ of \S{}2 and for any real deterministic $b_i$ with $|b_i|\le C/h$. Write
\[
 W_i=F_i-(1+b_i)F_{i-1}\quad(i\ge2),\qquad p_j=\|F_j\|_2^2 .
\]
We claim
\[
 \sum_{i\ge2}\|W_i\|_2^2\ \ge\
 \frac{\gamma}{h^2}\sum_{j\ge1}\min(j/h,R)p_j-o(h^{-2}).          \tag{4}
\]
The error is uniform for fixed $C,R,d$. We give the proof because using only an average collision probability against a vector depending on the graph could lose this inequality.

\textbf{Order of limits.} In \S{}3 fix the trial function (including its support) and $K$ before sending $N$ to infinity. The estimates with constants depending on $K$ only assert an upper limit for each such fixed choice. They suffice because we may then take arbitrarily large fixed $K$ and approximate the Airy ground state. In \S{}\S{}4--6 first choose the target accuracy, then the displacement $\sigma$ and support cutoff $R$ in (6). For this fixed $R$, the block, mixing and tree depths depend on $N$ as specified in \S{}4. All errors in (4) are uniform over the vectors on a graph with those properties. No union bound over vectors or all $R$ is being taken.

Partition time into blocks of $B$ steps, allowing an arbitrary offset modulo $B$. Use blocks $(l,l+B]$ with integer $l\ge1$. At time $l$, if the prefix survives, fix the last $\min(l,\lfloor Rh\rfloor)$ edges of that prefix as an old path. Otherwise take the empty target set. Select all good internal vertices of the old path and use as targets the directed edges entering such a vertex from outside the old path. Keep these targets fixed throughout the block. For $l+m\le t\le l+B$ let $A_t$ be the event that the edge at time $t$ is a target. On this event $F_t=0$ since the vertex has been visited before.

Mixing conditionally at time $j=t-m$ gives
\[
 \mathbb E[\mathbf1_{A_t}F_{t-m}^2]\ \ge\
 \left(\frac{\beta}{N}\min(l,Rh)-o(h/N)\right)p_{t-m}.             \tag{5}
\]
Indeed only surviving prefixes at $j$ contribute. The number of targets is $(d-2)(\min(l,Rh)+O(1)+O(s))$, with $s=o(h)$ as in \S{}4. In the bipartite case the available vertices of each color differ from half the path length by $O(1)+O(s)$ before multiplying by $d-2$, and the compatible transition probability doubles. The error can be taken additive, so short paths cause no problem.

For $0\le r\le K$, conditional on the history through $i=t-r$, the event $A_t$ has probability at most $q^{-r}$. More precisely, for fixed $i$ in this block there can be at most one $r$ in that range for which this conditional probability is nonzero. To see this, read the last $r$ steps backwards from the entering target edge. For $r\ge1$ they must follow a branch of its root all the way to the unique depth-$r$ vertex $X_i$. Distinct roots and depths have disjoint possible vertices. From such a vertex there is at most one eligible continuation, with probability $q^{-r}$. For $r=0$ the current vertex is itself a target root if the event holds. For $K<r<m$, first condition at $t-K$ to bound the probability by $q^{-K}$.

More explicitly, fix a single history in $\mathcal F_i$ and the block $(l,l+B]$ containing step $i$. Its targets were fixed at $l$ and are identical for all the indices below. Put $\omega_r=q^{-r}$ for $0\le r\le K$ and $\omega_r=q^{-K/2}$ for $K<r<m$. Almost surely,
\[
 \sum_{\substack{0\le r<m\\ l+m\le i+r\le l+B}}
 \frac{\Pr(A_{i+r}\mid\mathcal F_i)}{\omega_r}
 \le 1 + m q^{-K/2}.                                               \tag{5a}
\]
The short part has at most one nonzero summand and that summand is at most one. Each long term is at most $q^{-K/2}$. The bound is conditional before multiplication by the $\mathcal F_i$-measurable $W_i^2$. It therefore also applies to vectors constructed from the entire fixed graph.

On $A_t$ iterating the definition of $W$ and dividing by the product of the $1+b_i$ gives
\[
 F_{t-m}=-\sum_{r=0}^{m-1}
 \frac{W_{t-r}}{\prod_{i=t-m+1}^{t-r}(1+b_i)} .
\]
All coefficients have absolute value $1+O_C(m/h)$. Use weighted Cauchy--Schwarz with the weights in (5a). Their sum is $q/(q-1)+o(1)$. Taking expectations,
\[
 \mathbb E[\mathbf1_{A_t}F_{t-m}^2]
 \le \left(\frac q{q-1}+o(1)\right)
 \sum_{r=0}^{m-1}\frac{\mathbb E[W_{t-r}^2\Pr(A_t\mid\mathcal F_{t-r})]}{\omega_r}.
\]
Upon summing over $t$ in this block, the combined multiplier inside the sum for \textbf{each} $W_i^2$ is at most $1+m q^{-K/2}=1+o(1)$ by (5a). All the involved steps $i$ lie in $(l,l+B]$. Different blocks use disjoint steps.

Sum (5) and these upper bounds, replacing $\min(l,Rh)$ by $\min(t-m,Rh)$ with error at most $B=o(h)$. For each offset the omitted boundary times are harmless after averaging over all $B$ offsets. In fact every $j=t-m\ge B+1$ is counted for a fraction $(B-m+1)/B$ of offsets, and the initial $j\le B$ have weight at most $B$ before division by $N$. Since $\sum_j p_j=1$, all resulting additive errors are $o(h/N)$. This proves (4).

\section{Completing the lower bound}

Set $\Lambda=|a_1|\gamma^{2/3}$. For every $\varepsilon>0$ there exist $R<\infty$ and a bounded smooth real function $b$ on $[0,\infty)$, vanishing beyond $R$, such that
\[
 \gamma\min(x,R)-b'(x)-b(x)^2\ge \Lambda-\varepsilon\quad(x\ge0). \tag{6}
\]
Indeed for a fixed small $\sigma>0$ let $g(x)=\operatorname{Ai}(\gamma^{1/3}(x+\sigma)+a_1)$ and $b_*(x)=g'(x)/g(x)$. The denominator is positive and $b_*'+b_*^2=\gamma(x+\sigma)-\Lambda$. Multiply $b_*$ by a smooth cutoff $\chi$ between zero and one, equal to one up to $R/2$, zero after $R$, with derivative bounded by $C/R$. On the transition the left side of (6) is
\[
 (1-\chi)\gamma x+\chi(\Lambda-\gamma\sigma)
       +\chi(1-\chi)b_*^2-\chi'b_* .
\]
Since $b_*=O(1+\sqrt x)$ by the \href{https://dlmf.nist.gov/9.7}{Airy asymptotics}, take $\sigma$ small and then $R$ large to obtain (6).

For the minimizing $F$ in (2) we may suppose $\mathcal E(F)\le(\Lambda+1)/h^2$, since otherwise there is nothing to prove. Then $p_0+p_1=O_d(h^{-2})$ and $\sum_{i\ge2}\|F_i-F_{i-1}\|_2^2=O(h^{-2})$. Take $b_i=b(i/h)/h$. The elementary identity
\[
 \|W_i\|_2^2=(1+b_i)\|F_i-F_{i-1}\|_2^2
             -b_i(p_i-p_{i-1})+b_i^2p_{i-1}
\]
gives by summation
\[
 \sum_{i\ge2}\|W_i\|_2^2=
 \sum_{i\ge2}\|F_i-F_{i-1}\|_2^2+
 h^{-2}\sum_{j\ge1}(b'(j/h)+b(j/h)^2)p_j+o(h^{-2}).
\]
Indeed the first-order boundary term $b_2p_1$ is $O(h^{-3})$, the difference $b_{j+1}-b_j$ gives the derivative, and $b$ has bounded derivatives for the fixed choices. Combine this with (2), (4) and (6) to obtain $h^2\delta\ge\Lambda-\varepsilon-o(1)$. The graph properties in \S{}4 hold with probability tending to one for every fixed $R$. Taking $\varepsilon$ arbitrarily small finishes (1).

\section{Convergence in mean square}

In fact (1) holds in $L^2$ as well. Let $B_j=\sum_{k=3}^j C_k/q^k$ as in Part II and put $Y=B_{\lfloor h\rfloor+1}/h$. By (6) there and the triangle inequality for the $L^2$ norm,
$
 \left\|B_{\lfloor h\rfloor+1}-\sum_{k=3}^{\lfloor h\rfloor+1}\gamma_k\right\|_{L^2}
 \le O_d(1+h^2/\sqrt N)=o(h).
$
Conditioning on simplicity, or simplicity and connectivity, costs a bounded factor. Thus $Y\to1$ in $L^2$.

There is a deterministic domination $h^2\delta\le C_d(1+Y)$. Indeed for every $1\le j\le h$, (3) of Part II gives $\Delta_j\le C_d Y/h^2$. If $Y$ exceeds a small constant times $h^2$, use $\delta\le2$. Otherwise take $L=\lfloor\min(h,c_d h^2/Y)\rfloor$ with a sufficiently small $c_d$ (use $h$ for the minimum if $Y=0$). In this second case choose the threshold in the first case at most $c_d/2$, so $L\ge1$. Then $s_L\ge1/2$, and a sine trial in (1) of that note gives
$
 h^2\delta\le C_d\left(1+(Y/h)^2+Y\right)\le C'_d(1+Y).
$
The squares of $1+Y$ are uniformly integrable by $L^2$ convergence. So are the squared rescaled deficits, proving the strengthened assertion. In particular the variance of the normalized root $\lambda_m/\sqrt{d-1}$ is $o(N^{-4/3})$.

\section{What is used}

The upper bound uses only the short-cycle estimate of Part II. The lower bound uses a fixed two-sided spectral gap outside the trivial eigenspaces and the uniform exterior-branch estimate. The boundary cost at the first level uses $d>2$. No asymptotic assertion is made for varying $d$ in (1). The computations in the supplementary script \texttt{anc/check\_edge.py} check finite identities and special cases of the argument. They do not establish the limiting probability statement.

\division{Appendix A}{A fixed spectral gap for the two regular graph models}{APPENDIX A \enspace / \enspace SPECTRAL GAP}
Optional appendix to Part III, \S{}4. This supplies a direct counting proof of the spectral input needed there. It does not attempt the sharp second-eigenvalue bounds of Friedman or Brito, Dumitriu and Harris. We use only the positive limiting simplicity probabilities and uniformity after conditioning, proved in Part II, \S{}5.

\textbf{Proposition.} Fix $d\ge3$. There is $\eta_d>0$ such that with probability tending to one the following holds, along admissible total orders $N$.

\begin{itemize}
\item For a uniform labelled simple $d$-regular graph the adjacency operator on the orthogonal complement of the constants has every eigenvalue in $[-d+\eta_d,d-\eta_d]$.
\item For a uniform labelled simple $d$-regular bipartite graph with given parts of size $N/2$, the same assertion holds after excluding the constant and alternating directions.
\end{itemize}

We prove expansion in the two pairing models before conditioning on simplicity. In these counts, edges are counted with multiplicity and loops never cross a cut. Write $\partial U$ for the multiset of edges with just one endpoint in $U$. Expansion at least $a$ means $|\partial U|\ge a |U|$ whenever $|U|$ is at most half the order.

\section{Two counting inequalities}

For positive real $v\le cM$ and $c\ge1$,
\[
 \sum_{0\le j\le v}\binom Mj c^j
 \le (ecM/v)^v.                                                       \tag{1}
\]
Indeed multiply the sum by $z^v$ for $z=v/(cM)\le1$, bound by $(1+cz)^M$ and use $1+x\le e^x$. This works also for $v<1$. We use
\[
 \binom{dM}{dx}\ge\binom Mx^d,\qquad
 \binom Mx\ge(M/x)^x\quad(1\le x\le M),                              \tag{2}
\]
by choosing $x$ from each of $d$ blocks and by the product formula, respectively.

Set $\epsilon=10^{-3}$ and $\alpha=(d-2)/4$. For every $d\ge3$ we have
\[
 \epsilon\le\alpha,\qquad
 (ed/\epsilon)^\epsilon \le 1.99^\alpha \le 2^\alpha.                 \tag{3}
\]
For the middle inequality, at $d=3$ the logarithm on the left is less than $0.010$, that on the right greater than $0.16$. As real $d$ increases the respective derivatives are $\epsilon/d$ and $(\log 1.99)/4$.

\section{Ordinary pairing model}

Put $M=dN/2$. View the pairing as a uniform random ordering of the $2M$ sockets with consecutive pairs of positions joined. For a fixed set of $x$ vertices, $1\le x\le N/2$, the positions of its $dx$ sockets are uniform among the $\binom{2M}{dx}$ choices.

If exactly $j$ edges cross its cut, the number of position sets is
\[
 \binom Mj 2^j \binom{M-j}{(dx-j)/2}.
\]
Impossible terms are zero. The final factor is at most
$\binom{M}{\lfloor dx/2\rfloor}\le\sqrt{\binom{2M}{dx}}$.
Indeed $dx\le M$, so the binomial coefficients up to $\lceil dx/2\rceil$ are nondecreasing. In the Vandermonde sum for $\binom{2M}{dx}$ take just the term with lower indices $\lfloor dx/2\rfloor,\lceil dx/2\rceil$.

By (1)--(3), the probability that some $x$-set has at most $\epsilon x$ crossing edges is at most
\[
 \begin{aligned}
 \binom Nx \frac{(edN/(\epsilon x))^{\epsilon x}}{\sqrt{\binom{dN}{dx}}}
 &\le \left[(ed/\epsilon)^\epsilon (x/N)^{2\alpha-\epsilon}\right]^x\\
 &\le \left[2^\alpha (x/N)^{2\alpha-\epsilon}\right]^x .
 \end{aligned}                                                       \tag{4}
\]
At each fixed $x$ this tends to zero. Since $x/N\le1/2$, the last expression is bounded by $2^{-(\alpha-\epsilon)x}$, summable on positive integers. Extending each finite sum by zero, dominated convergence proves expansion at least $\epsilon$ with probability tending to one. In particular the factors depending on $x/N$ have been retained down to singletons.

\subsection*{Ruling out nearly bipartite graphs}

For some $b=b_d>0$, with probability tending to one every partition of the vertices into two classes leaves more than $bN$ edges within classes. To prove this, fix the first class of size $x$ and suppose there are at most $bN$ such edges. Then $|dx-M|\le bN$, because each crossing edge puts one of its positions in the class and each noncrossing edge changes this by at most one. For $j$ noncrossing edges there are at most $2^M\binom Mj$ position patterns. Each chosen noncrossing edge has two possible monochromatic assignments and every other edge has two orientations.

Write $H(t)=-t\log t-(1-t)\log(1-t)$, extended continuously at 0 and 1. For integers $v\in[0,L]$,
\[
 \binom Lv\ge e^{LH(v/L)}/(L+1).
\]
The index $v$ is a mode for the binomial law with parameters $L,v/L$ and therefore has probability at least $1/(L+1)$. With $0<b<d/4$, $x/N$ is within $b/d$ of $1/2$. Thus a union bound over at most $2^N$ choices, followed by (1), gives the upper probability bound
\[
 (2M+1)\exp\!\left(
 N\left[(1+d/2)\log 2 + b\log\frac{ed}{2b}
                  -d H(1/2-b/d)\right]\right).
\]
The expression in square brackets tends to $(1-d/2)\log 2<0$ as $b$ decreases to zero. Fix $b>0$ small enough to make it negative. This proves the claim.

\section{Pairing model with prescribed parts}

Let $n=N/2$. The $dn$ left sockets are matched to the $dn$ right sockets by a uniform bijection. Take a vertex set of size $t=x+y\le n$ with $x$ left and $y$ right vertices. By symmetry suppose $x\ge y$. If the cut has size at most $\epsilon t$, then $d(x-y)\le\epsilon t$ and
\[
 t/2\le x\le(1+\epsilon/d)t/2<t/1.99\qquad (t>0).
\]
The image of the $dx$ selected left sockets is a uniform $dx$-subset of the right sockets. Its symmetric difference from the $dy$ selected right sockets has cardinality exactly the cut size. The Hamming ball of radius $\epsilon t$ has at most $(edn/(\epsilon t))^{\epsilon t}$ subsets by (1), even if the size restriction is ignored.

As $y\le x\le n-y$ we have $\binom ny\le\binom nx$. The union probability for fixed sizes $x,y$ is at most
\[
 \begin{aligned}
 \binom nx\binom ny\,\frac{(edn/(\epsilon t))^{\epsilon t}}{\binom{dn}{dx}}
 &\le \frac{(edn/(\epsilon t))^{\epsilon t}}{\binom nx^{d-2}}\\
 &\le \left[(ed/\epsilon)^\epsilon\,
                 1.99^{-2\alpha}(t/n)^{2\alpha-\epsilon}\right]^t\\
 &\le \left[1.99^{-\alpha}(t/n)^{2\alpha-\epsilon}\right]^t .
 \end{aligned}                                                       \tag{5}
\]
Here (2) gives $\binom nx\ge(1.99n/t)^{t/2}$. There are at most $2(t+1)$ choices of sizes including a possible interchange. For each fixed positive $t$ the bound tends to zero, and $2(t+1)1.99^{-\alpha t}$ is summable. The total probability tends to zero. This proves expansion with probability tending to one also in the prescribed-part model.

\section{A cut estimate for the bipartite double cover}

By the simplicity estimates in Part II, conditioning on simplicity preserves all events of probability tending to one just proved. Work now with simple graphs. For the ordinary graph $G$ assume the two properties of \S{}2. Its bipartite double cover has vertices $(v,0),(v,1)$ and both edges $(u,0)(v,1),(u,1)(v,0)$ over each original edge $uv$.

For a subset of size $t\le N$ in the cover, partition the original vertices into $C$ with both copies selected, $A,B$ with just copy 0 or just copy 1 selected respectively, and $D$ with neither. Let $c=|C|$ and $z=|D|$. In particular $t=2c+|A|+|B|$ and $z=N-t+c$. Denote original internal edge counts by $e(U)$ and between-set counts by $e(U,V)$. The cover cut size is
\[
 2e(C,D)+e(C,A\cup B)+e(D,A\cup B)+2e(A)+2e(B).                      \tag{6}
\]
Set $\rho=\min(1/4,b/(4d))$. If $c\ge\rho t$, the cut dominates $|\partial C|$ and $c\le N/2$, giving at least $\epsilon\rho t$ edges. If $z\ge\rho t$, use $|\partial D|$ since $N-z=t-c\ge t/2$. Otherwise $c,z<\rho t$. Place $C\cup D$ with $A$ in a partition of $G$ against $B$. The same-class edges apart from those inside $A$ or $B$ number at most $d(c+z)$. Therefore
\[
 e(A)+e(B)\ge bN-d(c+z)\ge bN/2.
\]
By (6) this cut has at least $b t$ edges. Thus the double cover has expansion at least $a=\min(\epsilon\rho,b)>0$.

\section{From cuts to the spectrum}

Here is the required direction of Cheeger's inequality. In any $d$-regular graph with expansion at least $a>0$, a nonnegative vector $f$ supported on at most half the vertices satisfies
\[
 \sum_{uv\in E}|f_u^2-f_v^2|
 =\int_0^\infty |\partial\{v:f_v^2>s\}|\,ds
 \ge a\sum_v f_v^2 .
\]
Cauchy--Schwarz and $\sum_{uv\in E}(f_u+f_v)^2\le2d\sum_v f_v^2$ yield
\[
 \sum_{uv\in E}(f_u-f_v)^2\ge\frac{a^2}{2d}\sum_v f_v^2 .
\]
For any real vector $w$ orthogonal to the constants let $m$ be a median of its entries. Apply this estimate to the positive and negative parts of $w-m\mathbf1$. Their two edge energies sum to at most the energy of $w$, as is seen on each edge. Their squared norms sum to $\|w-m\mathbf1\|^2\ge\|w\|^2$. Since the edge energy is the form of $dI-A$, where $A$ denotes adjacency, all adjacency eigenvalues orthogonal to the constants are at most $d-a^2/(2d)$.

In the prescribed-part model apply the result with $a=\epsilon$. Changing the sign on one bipartition class reverses the adjacency eigenvalue and preserves the complement of the two trivial directions, giving the lower bound too. In the ordinary model use the double cover of \S{}4. Its adjacency matrix has diagonal blocks zero and both off-diagonal blocks equal to $A$. If $Aw=\xi w$ and $w$ is orthogonal to the constants, both $(w,w)$ and $(w,-w)$ are orthogonal to the cover constants, with eigenvalues $\xi,-\xi$. The upper bound for the cover thus controls $|\xi|$. Taking the smaller of the two positive gaps proves the proposition.

\clearpage
\fancyhead[L]{\footnotesize\sffamily\color{mute}REFERENCES}\phantomsection\addcontentsline{toc}{part}{References}
{\Large\bfseries\color{ink}References\par}
\medskip
\refentry{[HL]}{O. J. Heilmann and E. H. Lieb. \rref{https://doi.org/10.1007/BF01877590}{Theory of monomer-dimer systems}. \emph{Communications in Mathematical Physics} \textbf{25} (1972), 190--232.}
\refentry{[G]}{C. D. Godsil. \rref{https://doi.org/10.1002/jgt.3190050310}{Matchings and walks in graphs}. \emph{Journal of Graph Theory} \textbf{5} (1981), 285--297.}
\refentry{[MSS]}{A. W. Marcus, D. A. Spielman and N. Srivastava. \rref{https://doi.org/10.4007/annals.2015.182.1.7}{Interlacing families I: Bipartite Ramanujan graphs of all degrees}. \emph{Annals of Mathematics} \textbf{182} (2015), 307--325. \rref{https://arxiv.org/abs/1304.4132}{arXiv:1304.4132}.}
\refentry{[HPS]}{C. Hall, D. Puder and W. F. Sawin. \rref{https://doi.org/10.1016/j.aim.2017.10.042}{Ramanujan coverings of graphs}. \emph{Advances in Mathematics} \textbf{323} (2018), 367--410. \rref{https://arxiv.org/abs/1506.02335v4}{arXiv:1506.02335v4}.}
\refentry{[CM]}{G. Cohen and G. Maor. \rref{https://eccc.weizmann.ac.il/report/2026/163/}{Quantitative results on super-Ramanujan graphs}. \emph{Electronic Colloquium on Computational Complexity}, Report TR26-163 (2026).}
\refentry{[ACFK]}{M. Ab\'ert, P. Csikv\'ari, P. Frenkel and G. Kun. \rref{https://arxiv.org/abs/1405.3271}{Matchings in Benjamini--Schramm convergent graph sequences}. See Theorem 3.5.}
\refentry{[B]}{C. Bordenave. \rref{https://arxiv.org/abs/1502.04482}{A new proof of Friedman's second eigenvalue theorem and its extension to random lifts}. See Theorem 1.}
\refentry{[BDH]}{G. Brito, I. Dumitriu and K. D. Harris. \rref{https://arxiv.org/abs/1804.07808}{Spectral gap in random bipartite biregular graphs and applications}. See Theorem 4(i).}
\refentry{[DLMF]}{NIST Digital Library of Mathematical Functions. \rref{https://dlmf.nist.gov/9}{Chapter 9, Airy and Related Functions}, Sections 9.2, 9.7 and 9.9.}
\end{document}